%% file: global-controllability.tex
\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Exact Complexity of Global Controllability for Polynomial Systems},
  pdfauthor={Haibo Lu},
  pdfsubject={Exact steering, Diophantine equations and the arithmetical hierarchy},
  pdfkeywords={polynomial control systems, computability, global controllability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\GC}{\mathsf{GC}}
\newcommand{\NC}{\mathsf{NGC}}
\newcommand{\TOT}{\mathsf{Tot}}
\newcommand{\PiTwo}{\Pi^0_2}
\newcommand{\SiTwo}{\Sigma^0_2}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Reach}{\mathcal R}
\newcommand{\rank}{\operatorname{rank}}
\numberwithin{equation}{section}

\title[Exact complexity of global controllability]{The Exact Complexity of Global Controllability for Polynomial Systems}
\author[Haibo Lu]{Haibo Lu\\\normalfont\small Shanghai Institute of Technology}
\date{December 20, 2026}
\thanks{An earlier version appeared on GitHub
(\href{https://github.com/h-lu/polynomial-global-controllability/tree/b3770b2bb21a6429c335de3c776b41bae20221aa}{\texttt{h-lu/polynomial-global-controllability}},
commit \texttt{b3770b2}, December 20, 2026) and on Zenodo.
This version clarifies earlier results on prescribed time and the
proof of exact steering with one input.}

\begin{document}
\begin{abstract}
Global controllability of polynomial systems on $\mathbb R^n$ with
rational coefficients is known to be undecidable. We prove that it is
$\Pi^0_2$-complete and its failure is $\Sigma^0_2$-complete for
piecewise constant controls with finitely many pieces and no common
amplitude bound. The same classifications hold for steering in every
prescribed positive time. All four results hold in a fixed dimension
with integer drift of degree at most two and a single additive input
of fixed direction. We certify exact transfers on compact boxes and encode
unboundedness of a specified coordinate among integer solutions
of quadratic equations.
\end{abstract}
\maketitle

\section{From undecidability to an exact classification}\label{sec:intro}

Can every state be steered exactly to every target?
Liu and Shevchenko \cite[Theorem~6.2 and Corollary~6.3]{LS}
proved undecidability and showed that no algorithm halts exactly
on the controllable systems. A proposed theorem for homogeneous
drift \cite[Theorem~1]{HC} would rule out recognition of the
uncontrollable systems as well. We give an independent proof by
a five-segment construction.

Undecidability alone permits one-sided recognition. For example,
simulation detects halting on a given input. Theorem~\ref{thm:class}
settles the question of exact complexity in \cite[\S7]{LS}.
Global controllability is equivalent under computable many-one
reductions to halting on \emph{every} natural number input.

For $\dot\xi=f(\xi,u)$ and integer $j\ge1$, let $S(f,j,a)$ check a
certificate $a\in\N$ for transfers between all points of $[-j,j]^n$.
We prove
\[
\begin{aligned}
 \text{global controllability} &\iff \forall j\ \exists a\quad S(f,j,a)
     &&\quad (\PiTwo),\\
 \text{failure of controllability} &\iff \exists j\ \forall a\quad \neg S(f,j,a)
     &&\quad (\SiTwo).
\end{aligned}
\]
The test $S$ is decidable. All problems of these forms with decidable
tests reduce respectively to global controllability and to its failure.

\subsection{The classification}
We use the model of \cite[\S2.1]{LS}. The input is a finite description
of
\begin{equation}\label{sys}
 \dot\xi=f(\xi,u),\qquad \xi\in\R^n,\quad u\in\R^m,\quad
 f\in\Q[\xi,u]^n .
\end{equation}
The code specifies positive dimensions $n,m$, nonnegative
exponents and rational coefficients. Validity of a code is decidable. A control on a
finite interval $[0,T]$ is piecewise constant with finitely many pieces.
Both the amplitudes and the positive durations of the pieces are real.
There is no common amplitude bound. A trajectory must be absolutely
continuous on the whole interval and satisfy \eqref{sys} almost
everywhere. The empty control at $T=0$ leaves the state unchanged.

We write $\Reach_T(p)$ for the set of endpoints at time $T$ from
$p$ and $\Reach(p)=\bigcup_{T\ge0}\Reach_T(p)$ for its reachable
set. The arrival time may depend on the pair of states, or it
may be given in advance.
\begin{definition}\label{def:GC}
A system is \emph{globally controllable} if
\[
 \forall p,q\in\R^n\quad\exists T\ge0\qquad q\in\Reach_T(p).
\]
We denote the set of such codes by $\GC$ and its complement among
valid codes by $\NC$. Steering in \emph{every prescribed positive
time} means
\[
 \forall p,q\in\R^n\quad\forall T>0\qquad q\in\Reach_T(p).
\]
\end{definition}

The radius and the certificate code in the test $S(f,j,a)$
illustrate the two quantifiers in the following definition.
\begin{definition}\label{def:hierarchy}
A set $A\subseteq\N$ is $\PiTwo$ if there is a decidable predicate
$R$ such that
\[
 e\in A\quad\Longleftrightarrow\quad
 \forall i\in\N\ \exists a\in\N\qquad R(e,i,a).
\]
The complements of these sets form $\SiTwo$. A computable many-one
reduction from $A$ to $B$ is a total computable map $r$ with
$e\in A$ if and only if $r(e)\in B$. We write $A\le_m B$.
A set is \emph{hard} for a class if every set in the class
reduces to it, and \emph{complete} if in addition it belongs
to the class.
\end{definition}

We identify finite system codes with natural numbers. Our
classification is the same for both choices of arrival time
in Definition~\ref{def:GC}, even with just one scalar input.
\begin{theorem}\label{thm:class}
The set $\GC$ is $\PiTwo$-complete and $\NC$ is $\SiTwo$-complete.
The same classifications hold for steering in every prescribed
positive time and its failure. For some fixed $n_*$ they all hold
already for
\begin{equation}\label{one}
 \dot\xi=g(\xi)+e_{n_*}u,\qquad
 g\in\Z[\xi]^{n_*},\quad \deg g\le2,\quad u\in\R ,
\end{equation}
where $e_{n_*}$ is the last coordinate vector. The drift in
\eqref{one} may have linear and constant terms.
\end{theorem}

The classifications are unchanged if the constant pieces have
rational amplitudes and arbitrary positive real durations. They
hold for every class between these controls and locally essentially
bounded measurable controls (Proposition~\ref{prop:classes}).

A successful test at one radius certifies exact transfers between
all points of the box, including existence of the selected
trajectories up to arrival. Corollary~\ref{cor:boxes} gives a
limit to automated verification
even for \eqref{one}. Consider the box $[-1,1]^{n_*}$ and its
translate by $8e_1$.
Suppose either every transfer is possible at every positive time,
or the closure of the set reachable from the first box misses the
second. No algorithm can halt precisely in the latter case under
this promise.

\subsection{Earlier reductions and the choice of arrival time}
An algorithm \emph{recognizes} a set if it halts precisely on
its members. The recognizable sets are the recursively enumerable,
or $\Sigma^0_1$, sets. Their complements form $\Pi^0_1$.
Sontag \cite[\S\S2--3]{So88} conjectured in 1988 that global
controllability was undecidable but the controllable systems were
recursively enumerable. His setting also allowed nonsingular
algebraic state spaces.

\noindent\textbf{Stability of the origin.}
For $N\ge1$ and odd $d\ge1$, let $F$ be a homogeneous polynomial
vector field of degree $d$ on $\R^N$ with rational coefficients.
Write $\mathrm{HGAS}(N,d)$ for the set of such fields for which
the origin of $\dot x=F(x)$ is globally asymptotically stable
\cite[\S2.2]{LS}. This means that every solution exists on
$[0,\infty)$ and converges to zero, and the origin is Lyapunov
stable. Lyapunov stability requires that for each $\varepsilon>0$
some $\delta>0$ guarantee that all solutions with
$\norm{x(0)}<\delta$ exist and satisfy $\norm{x(t)}<\varepsilon$
for all $t\ge0$.

Liu and Shevchenko \cite[Theorems~4.1 and 5.1]{LS} construct
a system $\Sigma_F$ and an additive extension of it.
Each is globally controllable exactly when $F\notin\mathrm{HGAS}(N,d)$.
The oddness of $d$ ensures that $\norm{x}^{d+1}$ in their
equations (3.6)--(3.7) is polynomial.

Shevchenko, Liu and Liu \cite[Theorem~1.1 and Proposition~4.4]{SLL}
prove recursive enumerability of global asymptotic stability of
the origin for rational homogeneous fields. There is a single
$N_3$ such that for each fixed $N\ge N_3$ and each fixed odd
$d\ge3$, $\mathrm{HGAS}(N,d)$ is $\Sigma^0_1$-complete.
Thus $\overline{\mathrm{HGAS}(N,d)}\le_m\GC$ gives two
$\Pi^0_1$ lower bounds \cite[Theorem~6.2]{LS}. For each such
$N,d$, global controllability with $2N+2$ inputs and degree at
most $d+9$ is $\Pi^0_1$-hard with $N+1$ states, and also with
$3N+3$ states and additive inputs. The $\Pi^0_1$-completeness
observation at the end of \cite[\S6]{LS} concerns only the family
$\Sigma_F$ indexed by $F$. Liu and Shevchenko \cite[\S7]{LS}
ask whether $\mathrm{HGAS}(N,d)$ itself also reduces to $\GC$.

\noindent\textbf{Prescribing the time in these reductions.}
The results in \cite{LS} are stated for free arrival time.
We observe that the same two reductions give $\Pi^0_1$-hardness
for steering in every prescribed positive time. Indeed, the
right-hand side of $\Sigma_F$ in \cite[(3.6)]{LS} is homogeneous
of degree two in the controls. If a constant control $u$ produces
a path $\xi$ of duration $\sigma>0$, then $\sqrt{\sigma/r}\,u$
produces $\xi(\sigma t/r)$ on $[0,r]$ for any $r>0$. Zero input
keeps the state fixed.

In the additive extension \cite[\S5]{LS}, the old control $z$
satisfies $\dot z=u$. Given $T>0$, we join the initial $z$ to
zero and zero to the final $z$ by linear ramps of combined duration
less than $T$. We solve forward on the first ramp and backward on
the last. For sufficiently short ramps the solutions exist, since
$z$ stays bounded and the old field is bounded on compact sets.
In the controllable case the construction in
\cite[proof of Theorem~4.1(ii)]{LS} joins the resulting old states
using one unit coordinate input at a time. We divide the remaining
time among these segments. Suppose we allot time $r>0$ to a segment
of duration $\sigma>0$ in coordinate $j$. We let $z_j$ rise linearly
from zero to $\sqrt{3\sigma/r}$ in time $r/2$ and fall linearly
to zero in the next $r/2$, keeping the other components zero.
Then $\int_0^r z_j(t)^2\,dt=\sigma$, so the old path is traversed
exactly and $u$ is piecewise constant. If there are no middle
segments, we wait at $z=0$.

If $F\in\mathrm{HGAS}(N,d)$, each system has a nonempty proper
closed forward invariant set \cite[Theorems~4.1(i) and 5.1(i)]{LS}.
No state in that set can reach a state outside it at any time.

\noindent\textbf{Homogeneous drift.}
A public draft dated 13 December 2026
\cite[Theorems~1 and 9, \S7]{HC} proposes $\Sigma^0_1$-completeness
of ordinary global controllability for rational homogeneous drift
of degree at least two and a constant rational input matrix, with
the same control convention as in Definition~\ref{def:GC}.
It claims completeness already for integer homogeneous quadratic
drift in a fixed dimension with a fixed matrix having several
input columns. If this holds, a recognizer for $\NC$ restricted
to that family, run in parallel with its proposed recognizer for
controllability, would decide an undecidable problem. The claimed
completeness would also give $\mathrm{HGAS}(N,d)\le_m\GC$.

The same draft \cite[Theorem~4 and Corollary~5]{HC} derives
a bound of $K$ pieces for free arrival time and $2K+1$ for
each prescribed $T>0$ from a single certificate with $K$ pieces.
The certificate gives unit-time transfers in a box about zero.
By dilation one can shorten two such transfers, one to the origin
and one from it, and wait at zero for the remaining time.
Dilation also explains why one search $\exists a\, S(f,1,a)$
suffices for ordinary controllability (Section~\ref{sec:upper}).
Our reduction to \eqref{one} uses lower-order terms that break
this scaling. They allow us to encode unboundedness and obtain
$\PiTwo$-hardness with one input. Hardness for both first-level
classes alone would not give this conclusion.

Yamamoto \cite[Theorem~A]{Yam} gives an undecidability argument
for homogeneous bilinear systems on $\R^n\setminus\{0\}$ with
variable state and input dimensions, excluding the common
equilibrium. Sun \cite[Theorem~5.1]{Sun} proves that minimizing
the order of an endpoint variation over finite words with smoothly
varying durations and amplitudes is undecidable for polynomial
integrators.
Here we require exact transfers on all of $\R^n$, including the origin.

\subsection{Finite certificates and five-segment steering}
In a globally controllable system, any two states can be joined
by a finite sequence of constant controls for which the endpoint
map has full rank in the durations and amplitudes. Varying these
parameters gives a rational certificate for a neighborhood of the
pair. Finitely many such neighborhoods cover each compact box of
pairs. The test in Section~\ref{sec:upper} also checks existence
of the trajectories, since solutions can escape in finite time.

Given a system, we write a program that on input $i\in\N$
searches for a certificate at radius $j=i+1$ and halts at the
first success. It halts on every input exactly when the system is
globally controllable. For prescribed times we include a clock
and require a certificate at radius $j$ to cover all $T\in[1/j,j]$.

For the reverse reduction, we start with a single Diophantine
equation. Sontag \cite[\S4]{So} observed that one can encode such
an equation by asking whether a prescribed output value is ever
attained. For global controllability we must also prescribe the final
values of all auxiliary states. The following construction allows
us to do this whenever the equation has an integer solution.
\begin{theorem}\label{thm:direct}
No algorithm recognizes $\NC$. More precisely, from each integer
polynomial $P$ one can compute a system of total degree at most four
with integer coefficients and the following properties.
\begin{itemize}
\item If $P$ has no integer zero, the closure of the reachable set
from the origin misses the last coordinate unit vector, even with
essentially bounded measurable controls.
\item If $P$ has an integer zero, every ordered pair of states can be
joined by at most five constant control segments.
\end{itemize}
In either case, all essentially bounded measurable controls on finite
intervals admit solutions throughout those intervals from arbitrary
initial or terminal states.
\end{theorem}

By recursive enumerability \cite[Proposition~4.4]{SLL} and
the Diophantine representation theorem \cite[Theorem~6.4]{PD},
$\mathrm{HGAS}(N,d)$ reduces to integer solvability.
Theorem~\ref{thm:direct} therefore gives
$\mathrm{HGAS}(N,d)\le_m\GC$ independently of \cite{HC}.

In this construction each angle $x_i\in\R$ has an associated
planar state $z_i$. We add the pairings of these states with
rotating unit vectors to a scalar state $h$, obtaining the height
\[
 V=h+\sum_i\ip{z_i}{(\cos x_i,\sin x_i)}.
\]
The equation for $z_i$ includes a rotation at angular velocity
$\dot x_i$. Its contribution to $\dot V$ cancels the term from
differentiating $(\cos x_i,\sin x_i)$. In the absence of an integer
zero we obtain $\dot V\le-1/4$ almost everywhere along every
trajectory.

Given an integer zero, we steer the angle vector $x$ along three
line segments with two stops. At the first stop, which encodes the
zero, $V$ increases at a fixed positive rate. At the second, where
$x=0$, $V$ decreases at a fixed rate and we can independently reset
the planar states. One zero suffices because we can wait as long
as needed.

To obtain the universal quantifier in Theorem~\ref{thm:class},
we add linear damping. Waiting at a fixed zero now gives only
a bounded gain in height. We choose the forcing at an integer
zero $k$ to grow quadratically with $k_1$. The new system is
globally controllable exactly when $|k_1|$ is unbounded among
the integer zeros. Given a program, we choose equations whose
integer solutions have as first coordinates precisely the integers
$N\ge0$ for which the program halts on inputs $0,\ldots,N$.
This set is unbounded exactly when the program halts on every input.

In the controllable case of this quartic reduction, five segments
suffice even with a prescribed positive arrival time. Both
five-segment bounds use real amplitudes. The passage to \eqref{one}
preserves prescribed-time steering. We assert no segment bound
for \eqref{one} or for controls with rational amplitudes.

\noindent\textbf{Organization.}
Section~\ref{sec:direct} proves Theorem~\ref{thm:direct}.
Section~\ref{sec:hard} uses its rounding estimate for the lower
bounds in Theorem~\ref{thm:class}. Section~\ref{sec:upper} proves
the upper bounds by finite covers. Section~\ref{sec:control}
treats the changes of control class. Appendix~\ref{app:one}
reduces the systems of Section~\ref{sec:hard} to \eqref{one}.

\noindent\textbf{Conventions and notation.}
We take $\N=\{0,1,\ldots\}$. Unless specified otherwise, norms and
inner products are Euclidean, also on products of planes. Total
degree counts state and control variables together. A control
\emph{word} is a finite list of constant controls and their positive
durations, used in order.

\input{direct}
\input{classification}
\input{certificates}
\input{controls}
\appendix
\input{one-input}
\input{endmatter}

\end{document}

%% file: direct.tex
\section{A direct reduction from Hilbert's tenth problem}\label{sec:direct}

We start from the negative solution of Hilbert's tenth problem
\cite[pp.~1--3]{Mat}. Given an integer polynomial, it is
undecidable whether it has an integer zero
\cite[Corollary~6.5]{PD}. We first replace the equation $P=0$
by a system
\begin{equation}\label{integer}
 P_j(k)=0\quad (1\le j\le \ell),\qquad
 k\in\Z^d,\quad P_j\in\Z[k_1,\ldots,k_d],\quad \deg P_j\le2 .
\end{equation}
Whenever a monomial has degree greater than two, replace two of
its factors $u,v$ by a new variable $w$ and add $w-uv=0$.
Each replacement lowers the degree of that monomial by one.
Every original solution extends uniquely by the successive product
equations, and every solution of \eqref{integer} projects back.
We allow a dummy variable so that $d\ge1$, and keep the final
equation even when it vanishes identically, so $\ell\ge1$.

\subsection{An integer test at arbitrary distances from the origin}
We use one angle for each unknown and an extra angle to fix the
scale. Testing proximity to integers by a sine penalty goes back
to Richardson \cite[\S1]{Ric}. Poonen \cite[Theorem~9.2 and Remark~9.3]{PS}
discusses this argument and Laczkovich's variant without $\pi$ as
a coefficient. Homogenization at a nonzero period occurs
in the matrix-exponential reduction of \cite[\S5.2]{OPSW}.
For related quantitative sign tests with a weight growing at
infinity, see Yamamoto \cite[Lemma~2.1]{Yam} and
\cite[Lemma~7]{HC}.

Let $\tau=2\pi$, $D=d+1$, and $x=(x_0,\ldots,x_d)\in\R^D$.
Write
\[
 Q_j(x)=x_0^2P_j(x_1/x_0,\ldots,x_d/x_0)=x^\top A_jx .
\]
We use the expanded homogeneous polynomial also at $x_0=0$.
Put each mixed coefficient above the diagonal, so that $A_j$ is
an integer matrix. Define
\begin{equation}\label{scale}
 L=\max\Bigl(1,\max_j\sum_{p,q}|(A_j)_{pq}|\Bigr),
 \quad K=100L .
\end{equation}
At a given $x$ write $R=R(x)=\sqrt{1+\norm x^2}$ and
$M=M(x)=K^2R^2$. The weight $M$ is an integer polynomial.
With $e=(1,0)^\top$, let $E=(e,\ldots,e)$ and let
$U(x)$ have planar components
$U_i(x)=(\cos x_i,\sin x_i)^\top$, $0\le i\le d$.
Write $\chi(x)=\norm{U(x)-E}$.

Since a quadratic polynomial can have a gradient of order $R$,
we will need angular errors of order $1/R$.
\begin{lemma}\label{lem:round}
Suppose that
\begin{equation}\label{round}
 5<x_0<8,\qquad |Q_j(x)|\le3/4\quad(1\le j\le\ell),
 \qquad \chi(x)\le 2/(KR).
\end{equation}
Then there is a solution $k$ of \eqref{integer} such that
$\norm{x-\tau(1,k)}_\infty\le4/(KR)$.
\end{lemma}
\begin{proof}
Round each $x_i$ to a nearest multiple $\hat x_i$ of $\tau$.
For $\delta_i=|x_i-\hat x_i|\le\pi$, concavity of the sine on
$[0,\pi/2]$ gives
\[
 2\delta_i/\pi\le 2\sin(\delta_i/2)=\norm{U_i(x)-e}\le\chi(x).
\]
Hence $\norm{x-\hat x}_\infty\le4/(KR)<1$ and
$\hat x_0=\tau$. Write $\hat x=\tau(1,k)$.
Replacing the two factors in each product in turn, we obtain
\[
 |Q_j(\hat x)-Q_j(x)|
 \le L\frac{4}{KR}\left(2R+\frac{4}{KR}\right)
 \le\frac{12L}{K}<\frac14 .
\]
Thus $|\tau^2P_j(k)|=|Q_j(\hat x)|<1$.
Since $P_j(k)$ is an integer, it vanishes.
\end{proof}

\subsection{A polynomial system and a decreasing function}
We want the negative of the squared angular error $\chi(x)^2$
to appear in the derivative of a state function, although $\chi^2$
is not polynomial. For each $U_i(x)$ we introduce a planar state
rotating at the same angular velocity. A separate input in each plane will allow us to prescribe
the final planar states. The negative term quadratic in that
input will bound its effect on the derivative.

\begin{construction}\label{con:direct}
Use states $(x,z,h)\in\R^D\times(\R^2)^D\times\R$ and controls
$(u,v)\in\R^D\times(\R^2)^D$. Let
$J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
and $W(t)=(t-6)(7-t)$. Set
\begin{equation}\label{direct}
\begin{aligned}
 \dot x&=u,\\
 \dot z_i&=u_iJz_i+Me+v_i\qquad (0\le i\le d),\\
 \dot h&=W(x_0)-\sum_{j=1}^{\ell}Q_j(x)^2-DM
                -\ip{v}{E}-4\norm x^2\norm v^2 .
\end{aligned}
\end{equation}
\end{construction}

The system has $3D+1$ states and $3D$ inputs. All coefficients
are integers and the total degree is four. Given an essentially
bounded measurable control on a finite interval, we first integrate
$x$, then solve linear equations for $z$ and integrate $\dot h$.
The coefficients and forcing terms are bounded on the interval.
This gives existence and uniqueness throughout it in both time
directions.

We use the function
\begin{equation}\label{height}
 V(x,z,h)=h+\ip{z}{U(x)}.
\end{equation}
The planar states $z_i$ may start anywhere. Since
$\dot U_i=u_iJU_i$ and $J^\top=-J$, the rotation terms cancel
in the derivative of the pairing. Almost everywhere,
\[
 \frac{d}{dt}\ip{z}{U(x)}=\ip{ME+v}{U(x)} .
\]
Both $\norm{U(x)}^2$ and $\norm E^2$ equal $D$, so
$\ip{E}{U(x)}-D=-\chi(x)^2/2$. Hence
\begin{align}
 \dot V&=W(x_0)-\sum_j Q_j(x)^2-\tfrac12 M\chi(x)^2+C(x,v),
      \label{rate}\\
 C(x,v)&=\ip{v}{U(x)-E}-4\norm x^2\norm v^2 .\label{cost}
\end{align}
The right side of \eqref{rate} is independent of $z,h$.
At $x=0$ we have $C(0,v)=0$ for every $v$. Elsewhere the input
cannot offset an arbitrarily large penalty. Indeed,
$\chi(x)\le\norm x$ by the chord bound, and with
$r=\norm x\norm v$ we get
\begin{equation}\label{costbound}
 C(x,v)\le r-4r^2=\tfrac1{16}-4(r-\tfrac18)^2\le\tfrac1{16}.
\end{equation}

We can now use \eqref{rate} both to obstruct a transfer and to
choose the durations for steering.
\begin{proof}[Proof of Theorem~\ref{thm:direct}]
\emph{No integer zero.}
If the expression in \eqref{rate} exceeds $-1/4$, then
$W(x_0)>-5/16$ by \eqref{costbound}, so $5<x_0<8$ since
$W(t)=1/4-(t-13/2)^2$.
Also $W\le1/4$, whence
\[
 \sum_j Q_j(x)^2+\tfrac12 M\chi(x)^2<9/16 .
\]
Thus $|Q_j|<3/4$ and $M\chi^2<9/8<4$, which gives \eqref{round}. Lemma~\ref{lem:round} gives an
integer solution, a contradiction. Thus every admissible trajectory,
even for essentially bounded measurable controls, satisfies
\begin{equation}\label{descent}
 V(t)\le V(0)-t/4
\end{equation}
by absolute continuity. From the origin the reachable closure lies
in $\{V\le0\}$, which excludes $(0,0,1)$.

\emph{An integer zero.}
Let $k$ solve \eqref{integer} and put $x_*=\tau(1,k)$. We have
$U(x_*)=E$, $Q_j(x_*)=0$ and $W(\tau)>0$ since $6<\tau<7$.
For prescribed initial and final states use the following five
segments. On each moving segment $x$ traverses the line between
the indicated endpoints at constant velocity. Only the fourth
segment uses a possibly nonzero $v$.
\[
\begin{array}{c|ccccc}
 \text{segment} &1&2&3&4&5\\ \hline
 x & x_{\rm in}\to x_* & x_* & x_*\to0 &0&0\to x_{\rm out}\\
 \text{duration}&1&T&1&s&1
\end{array}
\]
On the two stationary segments the rates in \eqref{rate} are
$W(\tau)$ and $W(0)=-42$. Let $I$ be the sum of the changes in $V$
on the three moving segments. By \eqref{rate}, $I$ depends only
on their $x$ paths. With
$\Delta=V_{\rm out}-V_{\rm in}-I$ we can take
\begin{equation}\label{times}
 T=\frac{1+\Delta^2+\Delta}{W(\tau)},\qquad
 s=\frac{1+\Delta^2}{42}.
\end{equation}
Both times are positive and $T W(\tau)-42s=\Delta$.

The last segment has already been fixed. Solving its linear
$z$ equation backward gives the required value $z_4$ at the end
of the fourth segment. If $z_3$ is the value after the third, we
take the constant $v=(z_4-z_3)/s-M(0)E$ on the fourth.
This gives $z_4$ without changing the chosen rate of $V$.
We have prescribed the final $x,z,V$, hence also
$h=V-\ip{z}{U(x)}$.

\emph{Recognition.}
All coefficients in \eqref{direct} are computed from $P$ by
integer operations. The number $\tau$ enters the choice of a
control, never the input code. Run a putative recognizer for
$\NC$ on \eqref{direct} in parallel
with an enumeration of integer tuples testing $P=0$. Exactly one
search succeeds. This would decide Hilbert's tenth problem.
\end{proof}

A pair of low-dimensional examples illustrates the distinction between
real and integer solutions.
\begin{example}\label{ex:seven}
For $P(t)=t-2$ and $\widetilde P(t)=2t-1$, Construction~\ref{con:direct}
gives seven states, six controls and $K=300$ in both cases.
Only the last equation differs. Subtracting its second version
from its first gives
\[
 (2x_0x_1-x_0^2)^2-(x_0x_1-2x_0^2)^2
       =3x_0^2(x_1^2-x_0^2).
\]
The first system admits all transfers through $x_*=\tau(1,2)$.
The only root of the second polynomial is $1/2$. Thus
\eqref{descent} holds for every trajectory of the second system.
\end{example}

%% file: classification.tex
\section{Unbounded integer coordinates and prescribed time}\label{sec:hard}

The two time requirements in Definition~\ref{def:GC} can differ
even for \eqref{direct}. If $P$ has an integer zero, the system is
globally controllable by Theorem~\ref{thm:direct}.
Yet \eqref{rate} and \eqref{costbound}
give $\dot V\le 1/4+1/16=5/16$, so in time $T$ the height can
increase by at most $5T/16$. To reach arbitrarily large heights
at a prescribed time, we now use a forcing of order $k_1^2$
at solutions of \eqref{integer}. Linear damping limits the gain
from waiting at any one solution.

\subsection{The integer problem}
The relevant property of \eqref{integer} is
\begin{equation}\label{projection}
 \forall B\in\N\ \exists k\in\Z^d\qquad
 |k_1|>B\quad\text{and}\quad P_1(k)=\cdots=P_\ell(k)=0 .
\end{equation}
The number of solutions alone would give a different test. For example,
$k_1=3$ in two variables has infinitely many solutions and fails
\eqref{projection}, whereas $k_1=k_2^2$ satisfies it.

\begin{lemma}\label{lem:proj}
For some fixed $d,\ell$, property \eqref{projection} is $\PiTwo$-complete
for systems of integer polynomials of degree at most two.
\end{lemma}
\begin{proof}
The quantifiers in \eqref{projection} give membership, since integer tuples have
effective natural number codes. Let $\TOT$ be the indices of machines
that halt on every natural number input. This set is $\PiTwo$ by using
the running time as the existential witness. Conversely, for any
decidable predicate $R(e,i,j)$, compile $e$ into a machine that on
input $i$ searches for a $j$ satisfying $R(e,i,j)$ and halts when
it finds one. This proves $\PiTwo$-hardness of $\TOT$.

Consider the recursively enumerable set
\begin{equation}\label{initialsegment}
 S=\{(e,N)\in\N^2:\text{machine }e\text{ halts on inputs }0,\ldots,N\}.
\end{equation}
It is recursively enumerable also as a subset of $\Z^2$. We use
the integer form of the Davis--Putnam--Robinson--Matiyasevich
theorem \cite[Theorem~6.4]{PD}. Every recursively enumerable
subset of $\Z^a$ is the projection of the integer zeros of an
integer polynomial. Fix such a polynomial for $S$.
Apply the product substitutions of Section~\ref{sec:direct} before
specializing $e$, and designate $N$ as $k_1$. The resulting numbers
of variables and equations are fixed. Once this one finite polynomial is fixed, the coefficients after
specialization are computable from $e$ by integer arithmetic.

The possible values of $k_1$ comprise all of $\N$ for $e\in\TOT$.
If the machine fails to halt on input $i$, all possible $k_1$
satisfy $0\le k_1<i$. Negative values are excluded by the choice of
$S$ as a subset of $\Z^2$. This proves the reduction.
\end{proof}

\subsection{A bound valid for every control}
Multiplying $W(x_0)$ by $x_1^2$ in \eqref{rate} would also allow
large errors in $Q_j(x)$ when $|x_1|$ is large. We amplify the tests
as well. Positive forcing will require the new input $b$ to
approximate $(K+1)R^2$ with relative error $O(1/R)$. With a second
input $Y$ we can then test $bQ_j(x)$ using the quadratic
expression $x^\top A_jY$.

\begin{construction}\label{con:damped}
Keep the states $(x,z,h)$ and inputs $(u,v)$ of \eqref{direct}, and
add inputs $b\in\R$ and $Y\in\R^D$. Put $A=K+1$ and set
\begin{equation}\label{loss}
 \mathcal E(x,b,Y)=(b-A R^2)^2+\norm{Y-bx}^2
                       +\sum_{j=1}^{\ell}(x^\top A_jY)^2 .
\end{equation}
With $R^2=1+\norm x^2$, use the equations
\begin{equation}\label{damped}
\begin{aligned}
 \dot x&=u,\qquad
 \dot z_i=-z_i+u_iJz_i+b^2e+v_i,\\
 \dot h&=-h+x_1^2 W(x_0)-\mathcal E(x,b,Y)-1\\
       &\hspace{2em}{}-Db^2-\ip vE-4\norm x^2\norm v^2 .
\end{aligned}
\end{equation}
\end{construction}
The system has $3D+1$ states and $4D+1$ inputs. The coefficients
are integers and the total degree is four. The same triangular
solution procedure as for \eqref{direct} gives existence on every
finite interval in both directions.

For $V$ from \eqref{height} the damping terms add up to $-V$.
Repeating the pairing calculation gives
\begin{equation}\label{forcing}
 F:=\dot V+V=x_1^2 W(x_0)-\mathcal E(x,b,Y)-1
                  -\tfrac12 b^2\chi(x)^2+C(x,v).
\end{equation}
We use $F$ also for the function on the right, which is independent
of $z,h$. To bound the height it is enough to control $F$ at
points where it is positive.
\begin{lemma}\label{lem:positive}
At every state and control with $F>0$ there is a solution
$k$ of \eqref{integer} such that
\[
 |x_1-\tau k_1|<1,\qquad F\le x_1^2/4 .
\]
\end{lemma}
\begin{proof}
By \eqref{costbound} and \eqref{forcing}, positivity implies
$W(x_0)>0$, so $6<x_0<7$, and
\begin{equation}\label{errors}
 \mathcal E+\tfrac12 b^2\chi(x)^2 < x_1^2 W(x_0)
 \le x_1^2/4\le R^2/4 .
\end{equation}
By \eqref{loss}, $|b-AR^2|<R/2$, or equivalently
$|b/(AR^2)-1|<1/(2AR)$.
Since $b>AR^2-R/2\ge KR^2>0$, we obtain
$\chi(x)<1/(\sqrt2 KR)$ and
\[
 \norm{x-Y/b}<1/(2KR),\qquad |x^\top A_jY/b|<1/(2KR).
\]
Consequently
\[
 |Q_j(x)|\le |x^\top A_jY/b|+|x^\top A_j(x-Y/b)|
       \le\frac{1+LR}{2KR}\le\frac{L}{K}.
\]
Lemma~\ref{lem:round} now applies. The upper bound on $F$ follows
from \eqref{forcing} and \eqref{costbound}.
\end{proof}

Suppose $|k_1|\le B$ for every solution, with $B\ge0$.
Lemma~\ref{lem:positive} gives
\begin{equation}\label{barrier}
 \dot V+V\le H_B,\qquad H_B=(7B+1)^2/4
\end{equation}
almost everywhere along every trajectory driven by an essentially
bounded measurable control. Indeed, at positive values of $F$ we have
$|x_1|<7B+1$. Integrating \eqref{barrier} gives
$V(t)-H_B\le e^{-t}(V(0)-H_B)$. Thus the proper closed set
$\{V\le H_B\}$ contains the origin and is forward invariant.
If \eqref{integer} has no solution, $F\le0$ everywhere and we
can instead use $\{V\le0\}$.

\subsection{Five segments in any positive time}
When \eqref{projection} holds, there is no bound of the form
\eqref{barrier}. We show that the available large forcing compensates
for the damping and the time spent on the moving segments.

\begin{proposition}\label{prop:exact}
For \eqref{damped}, global controllability is equivalent to
\eqref{projection}. In the controllable case any two states can
be joined in every prescribed time $T>0$ by five constant segments.
\end{proposition}
\begin{proof}
If \eqref{projection} fails, the proper closed set $\{V\le H_B\}$
is forward invariant by \eqref{barrier}, so global controllability
fails. Conversely, assume \eqref{projection}, fix both states and
put $c=T/4$. For an integer solution $k$, write $x_*=\tau(1,k)$.
For $0<\gamma<c$ and $s=2c-2\gamma$, we follow the path
in \eqref{lengths} at constant velocity on each segment.
\begin{equation}\label{lengths}
\begin{array}{c|ccccc}
 \text{segment} &1&2&3&4&5\\ \hline
 x & x_{\rm in}\to x_* & x_* & x_*\to0 &0&0\to x_{\rm out}\\
 \text{duration}&\gamma&c&\gamma&s&c
\end{array}
\end{equation}
On the moving pieces set $b=0$, $Y=0$, $v=0$. The final piece
is independent of $k,\gamma$. Solve it backward to obtain the
required fourth endpoint $(0,z_4,h_4)$ and its height $V_4$.

At $x_*$ on the second piece take
$b=A(1+\norm{x_*}^2)$, $Y=bx_*$ and $v=0$. Then
$\mathcal E=0$, $\chi=0$, and
\begin{equation}\label{gain}
 F=G_k=(\tau k_1)^2 W(\tau)-1 .
\end{equation}
At zero on the fourth piece take $b=0$ and $Y=(a,0,\ldots,0)$.
The equations there are
\begin{equation}\label{reset}
 \dot z=-z+v,\qquad \dot V+V=-A^2-1-a^2 .
\end{equation}

Let $V_4^0$ denote the fourth terminal height for $a=0$,
which is independent of $v$. For fixed $k$ let $C_k\ge1$ bound
$|F|$ on the first and third pieces. This is possible independently
of $\gamma$, because \eqref{forcing} contains no $u$ and $x$ remains
on two fixed line segments. The first four pieces have total length
$3c$. If $G_k>0$, integration of \eqref{forcing} gives
\begin{equation}\label{overshoot}
 V_4^0\ge e^{-3c}V_{\rm in}
     +e^{-2c}(1-e^{-c})G_k-(A^2+1)-2\gamma C_k .
\end{equation}
In fact the second piece contributes
$e^{-(2c-\gamma)}(1-e^{-c})G_k$, and the weight of the forcing
at every time is at most one.
First choose $k$ so that $G_k>0$ and the right side of
\eqref{overshoot} without $-2\gamma C_k$ exceeds $V_4+1$.
This is possible by \eqref{projection} and \eqref{gain}.
Then choose $0<\gamma<\min(c,1/(2C_k))$. Thus $V_4^0>V_4$.

Writing $z_3$ for the value at the end of the third piece, take
\[
 v=\frac{z_4-e^{-s}z_3}{1-e^{-s}},\qquad
 a=\sqrt{\frac{V_4^0-V_4}{1-e^{-s}}}
\]
on the fourth. By \eqref{reset} this gives the prescribed $z_4,V_4$
and hence $h_4$. The last piece reaches the target at time $4c$.
\end{proof}

Lemma~\ref{lem:proj} and Proposition~\ref{prop:exact} prove both
$\PiTwo$ lower bounds in Theorem~\ref{thm:class} for systems of
fixed dimensions and degree four. Complementing both sides of each
reduction gives the corresponding $\SiTwo$ lower bound for failure.

%% file: certificates.tex
\section{Finite certificates for exact transfers}\label{sec:upper}

We return to arbitrary rational polynomial systems \eqref{sys}.
For each integer $j\ge1$ we will search for a finite certificate
covering all pairs in $[-j,j]^{2n}$. It must guarantee both exact
arrival and existence throughout the selected trajectories. An
approximation of a single endpoint would give neither conclusion.
For homogeneous drift, \cite[Lemma~2 and Theorem~4]{HC}
uses a full-rank return to zero, strict inequalities on endpoint
coordinates and bounds along the whole trajectory. Here we allow
the durations to vary and construct local certificates about
arbitrary ordered pairs.

\subsection{Full rank at a prescribed target}
For $k\ge1$ write $p=((t_i,u_i))_{i=1}^k$ for the durations $t_i>0$
and amplitudes $u_i\in\R^m$ of the segments. Denote by $\Phi_k(x,p)$
the endpoint from $x$. Its domain consists of pairs $(x,p)$ for
which the trajectory exists through all $k$ segments. The domain
is open and the map is smooth by smooth dependence on a finite
interval, applied successively to the constant-control flows.
For fixed $p$ the map in $x$ is a local diffeomorphism. The local
inverse runs the segments backward in reverse order.

Under global controllability we claim that for every $x,y$ there
are $k,p$ with
\begin{equation}\label{rank}
 \Phi_k(x,p)=y,\qquad \rank D_p\Phi_k(x,p)=n .
\end{equation}
Indeed, for fixed $x$ the images of the maps $p\mapsto \Phi_k(x,p)$
cover $\R^n\setminus\{x\}$. If all derivatives had rank less than
$n$, each image would have measure zero by Sard's theorem
\cite{Sard}. Thus one of the maps has a full-rank point.
From its endpoint $z$, append a fixed word taking $z$ to $y$,
using the empty word if $z=y$. The derivative of the appended
map in its initial state is invertible, so the original columns
still span $\R^n$. This proves \eqref{rank}, including for $x=y$.

\subsection{A local certificate}
We use the maximum norm throughout the rest of this section.
We will vary a word over a cube so that the endpoint approximates
an affine function of the parameters, with a strict error bound.
Let $C,D\subset\R^n$ be
closed boxes with rational endpoints and nonempty interiors.
Take a rational $\rho>0$ and a rational affine family
$p(w)=p_0+Lw$, $w\in U=[-1,1]^n$. We require strictly positive
durations on $U$, existence for all $(x,w)\in C\times U$ and
\begin{equation}\label{cert}
 \max_{x\in C,\,y\in D,\,w\in U}
 \norm{\Phi_k(x,p(w))-y-\rho w}_\infty<\rho .
\end{equation}
For fixed $x,y$ in these boxes the continuous map
\[
 w\longmapsto w-\rho^{-1}(\Phi_k(x,p(w))-y)
\]
takes $U$ into itself. A fixed point, which exists by Brouwer's
theorem, gives an exact transfer from $x$ to $y$.

Conversely, let $x_*,y_*$ be any two states in a globally controllable
system. At a parameter $p_*$ from \eqref{rank}, let $B$ be a right
inverse of $D_p\Phi_k(x_*,p_*)$. Differentiability gives
\[
 \Phi_k(x_*,p_*+\rho Bw)=y_*+\rho w+o(\rho)
\]
uniformly on $U$ as $\rho\downarrow0$. Take a positive rational
$\rho$ small enough that the error is less than $\rho/4$ and the
family is in the domain. By compactness of the family and openness
of the domain, we can perturb $p_*,\rho B$ to rational $p_0,L$
and choose small rational boxes $C,D$ about $x_*,y_*$. Continuity
ensures \eqref{cert}, with $(x_*,y_*)$ in the interior of
$C\times D$.

\subsection{A finite test with rational arithmetic}
We give a test that also deals with systems having finite escape
times. Rescale each segment to unit length. Its equation is
\[
 \dot z=g_i(z,w)=t_i(w) f(z,u_i(w)),\qquad i=1,\ldots,k.
\]
For a proposed integer $R>1$, take common positive integer bounds
$B_0,L_0$ for $\norm{g_i}_\infty$ and the maximum absolute row
sum of $D_zg_i$ on $\norm z_\infty\le R$, $w\in U$.
Termwise absolute bounds suffice since $g_i$ is polynomial.

From $z_N(0)=x$ perform $N$ explicit Euler steps per segment
and interpolate linearly between vertices. Put
$e_N=B_0\,3^{kL_0}/N$. In addition to positivity of all durations
on $U$, the test requires, on $C\times D\times U$,
\begin{equation}\label{etest}
\begin{aligned}
 e_N&<1,\\
 \norm{z_N(l/N)}_\infty&<R-1 &&(0\le l\le kN),\\
 \norm{z_N(k)-y-\rho w}_\infty+e_N&<\rho .
\end{aligned}
\end{equation}
With exact arithmetic these are finitely many strict polynomial
inequalities on rational
boxes. One finite check uses a rational grid supplied in the
certificate. Evaluate the Euler recursion by interval arithmetic
on each cell, rounding the vertices outward to a supplied dyadic
precision. Accept only if the resulting upper bounds satisfy
\eqref{etest}. For fixed $R,N$ this involves finitely many sums
and products. Induction on the operations shows that the interval
widths for the Euler vertices tend uniformly to zero as the
subdivision mesh and the rounding unit tend to zero. Thus strict inequalities valid on the box
admit finite verification, since each has positive uniform slack.
In fact $D$ needs no subdivision. For fixed $x,w$ each coordinate
of the endpoint difference is affine in a single coordinate of
$y$ with coefficient $-1$. Its largest absolute value on $D$ is
attained at an endpoint of that coordinate interval.

We next show that the test is sound, and that every family
satisfying the local conditions passes for some finite data.
If the vertex bounds hold, the interpolant stays inside the
box of radius $R-1$. Its displacement within a step is at most
$B_0/N$, so its differential equation residual is at most
$L_0 B_0/N$ almost everywhere. Until the first exit of the
true solution $z$ from the box of radius $R$, Gronwall's
inequality gives
\begin{equation}\label{gron}
 \norm{z(t)-z_N(t)}_\infty
 \le (B_0/N)(e^{L_0t}-1)<e_N,\qquad 0\le t\le k .
\end{equation}
This excludes an exit. Continuation on compact sets yields existence
up to $k$, and the final test gives \eqref{cert}.

Conversely, suppose that the family exists throughout and satisfies
\eqref{cert}. By compactness and continuous dependence choose $R$
so that all true solutions stay inside the box of radius $R-2$.
Apply \eqref{gron} now up to a first exit of the interpolant from
the box of radius $R$. The same residual bound holds up to that
time, since all preceding Euler vertices are in the box.
For $e_N<1$ the exit is impossible, and the vertex bounds hold.
Choosing $N$ so that $2e_N$ is also less than the slack in
\eqref{cert} gives the last inequality of \eqref{etest}.

A scalar example illustrates why the test checks the intermediate
vertices and why it can succeed even with finite escape.

\begin{example}\label{ex:escape}
Consider $\dot x=x^2/4096+8u+u^3$. For $u=0$ and $x(0)>0$ the
solution escapes at $4096/x(0)$. To certify all transfers on
$[-1,1]$, take the two initial boxes $[-2,1/8]$ and $[-1/8,2]$
and the common target box $[-2,2]$. Their interiors cover the
required pairs. Use one unit segment with $u=w$, $\rho=8$,
$R=13$ and $N=36$. We may take $B_0=10$ and $L_0=1$, hence
$e_N=5/6$.

Subdivide $[-1,1]$ for $w$ into $16$ equal intervals and round
each Euler vertex outward to multiples of $2^{-16}$. Up to the
first vertex that could violate the margin, every vertex interval
has absolute values bounded by
\[
 2+9+13^2/4096+36\cdot 2^{-16}<12 .
\]
Thus none violates it. In the final subtraction the two interval
evaluations of $8w$ can differ by at most $8/8=1$. The initial
and target coordinates contribute at most $4$, and $w^3$ at most
$1$. The endpoint bound including $e_N$ is therefore at most
\[
 4+1+1+13^2/4096+36\cdot 2^{-16}+5/6<8 .
\]
This proves \eqref{etest} by rational arithmetic.
\end{example}

\subsection{From boxes to the whole state space}
Let $S(f,j,a)$ mean that $a$ encodes a finite list of passing
certificates whose open interiors
$\operatorname{int}(C\times D)$ cover $[-j,j]^{2n}$.
This predicate is decidable. For the covering test, cut each
coordinate at all relevant rational endpoints and test each cut
point as well as one point per intervening interval, taking all
products of these choices. Membership of a point in each open
box is constant on each such cell. We have proved
\begin{equation}\label{piupper}
\begin{aligned}
 f\in\GC &\quad\Longleftrightarrow\quad
   \forall j\ge1\ \exists a\in\N\ S(f,j,a),\\
 f\in\NC &\quad\Longleftrightarrow\quad
   \exists j\ge1\ \forall a\in\N\ \neg S(f,j,a).
\end{aligned}
\end{equation}
Indeed, in a globally controllable system the local certificates
cover each compact box and have a finite subcover there. Conversely,
each ordered pair belongs to some box and the fixed point argument
gives the transfer. Taking complements among valid codes gives
the second equivalence and thus both upper bounds.

An equivalent test for ordinary controllability covers just the
diagonal $\{(x,x):x\in[-j,j]^n\}$ for each $j$. Indeed, if
$(x,x)$ is interior to $C\times D$, all points in
$\operatorname{int}(C\cap D)$ can reach one another. The
equivalence classes of mutual reachability are then open, so by
connectedness there is just one. Boscain, Cannarsa, Franceschi
and Sigalotti \cite[Theorem~1]{BCFS} prove a stronger local
criterion for $C^1$ systems on connected manifolds. With either
piecewise constant or essentially bounded controls, it suffices
that each point can reach a neighborhood of itself.

For steering in every prescribed positive time, augment the endpoint
by the clock $\dot\theta=1$, with $\theta(0)=0$. For fixed $x$ and
target $(y,T)$, the augmented images with total duration less than
$T$ cover $\R^n\times(0,T)$ under the prescribed-time hypothesis.
Sard's theorem gives a point of rank $n+1$ at some time $t<T$.
Append a fixed word of duration $T-t$ to reach $y$. Its derivative
in the initial state and clock is block diagonal with an invertible
state block and clock entry one, so the rank is preserved.
Use parameter boxes of dimension $n+1$ in \eqref{cert} and the
augmented equations in \eqref{etest}. Shifting the initial clock
by $\delta$ changes only the final clock, by $\delta$.
Thus the strict margin in \eqref{cert} allows a closed rational
interval about zero for the initial clock, with zero in its
interior. We require coverage only on the slice $\theta(0)=0$,
where the boxes are
\[
 [-j,j]^{2n}\times[1/j,j],\qquad j\ge1 .
\]
The tests of the interiors now include all faces of this slice,
also when $j=1$ and the time interval is a singleton. This gives
the same upper bounds. Any decidable restriction on the codes, in
particular \eqref{one}, inherits these bounds.

For comparison, if $f(x,u)=g(x)+Bu$ with $g$ homogeneous of degree
$d\ge2$ and $B$ constant, ordinary global controllability is
equivalent to the single search $\exists a\, S(f,1,a)$.
Indeed, for $\lambda>0$ the trajectory and input
\[
 \lambda x(\lambda^{d-1}t),\qquad \lambda^d u(\lambda^{d-1}t)
\]
satisfy the same system. Any two states can first be divided by a
common $\lambda$ to bring them into the unit box. The converse is
\eqref{piupper}. This recovers the enumerability assertion for the
homogeneous class in \cite[Theorem~4]{HC}.

%% file: controls.tex
\section{Control classes and exact arrival}\label{sec:control}

The reductions give steering with piecewise constant controls and
obstructions valid even for essentially bounded measurable controls.
For the upper bounds we pass from measurable steering to control words.
By a result of Grasse and Sussmann \cite{GS}, as stated by
Sontag and Qiao \cite[pp.~122, 124, Theorem~4]{SQ}, ordinary global
controllability with essentially bounded measurable controls
implies that every pair can be joined by a word for which the
endpoint map has full rank in the durations alone, with the
amplitudes fixed. In \eqref{rank} we varied both durations and
amplitudes. We give an argument for both time conventions that
also permits a restriction to rational amplitudes.

We first record a local observation about flows that will also be
used in Appendix~\ref{app:one}. A word of vector fields acts by their
successive flows. We always require each piece to exist throughout
its duration.

\begin{lemma}\label{lem:patch}
Fix a point $p$ and a nonempty family of smooth vector fields on
Euclidean space. For each word from $p$, take the rank of its
endpoint map with respect to the durations, keeping the list of
fields fixed.

For $\delta>0$ let $r_+(\delta)$ be the maximum rank over all words
with positive durations of sum less than $\delta$. Their endpoints
contain a nonempty embedded smooth patch of dimension $r_+(\delta)$
tangent to every field in the family.

Let $r_{\pm}$ be the maximum rank over all words with arbitrary
signed durations and no total time bound. Their endpoints contain
an embedded smooth patch of dimension $r_{\pm}$ through $p$
tangent to every field in the family.
\end{lemma}
\begin{proof}
Write $r$ for the maximum in the case under consideration.
There is a word attaining the maximum since the possible ranks
are integers between zero and the dimension of the space.
In the signed case append the fixed inverse of that word. The
endpoint is now $p$ and the rank is preserved by the local
diffeomorphism at the end. In either case vary $r$ independent
duration coordinates on a small open neighborhood. The inverse
function theorem applied to a choice of $r$ output coordinates
gives an embedded patch, a single point if $r=0$.

At each of its points append the flow of any one field. At zero
new duration the additional derivative column is the value of
that field. A transverse column would give rank at least $r+1$,
which persists for sufficiently small positive duration. The
total time in the first case is still less than $\delta$.
This contradicts maximality.
\end{proof}

For exact global steering we can even restrict the amplitudes
to a countable set while retaining arbitrary real durations.
\begin{proposition}\label{prop:classes}
Either property in Definition~\ref{def:GC} holds for locally
essentially bounded measurable controls if and only if it holds
for finite piecewise constant controls with rational amplitudes.
This equivalence includes every intermediate class, in particular
finite piecewise constant controls with real amplitudes.
\end{proposition}
\begin{proof}
It suffices to pass from measurable controls to rational amplitudes.
We use three steps. For the prescribed-time problem include the clock
$\dot\theta=1$ in the state throughout the proof.

\smallskip
\noindent\textbf{Step 1. Signed flow words connect the space.}
For each $a\in\Q^m$ take the field obtained by holding the
control at $a$. Define an orbit
by allowing arbitrary signed durations, including the empty word.
These orbits partition the space because signed words can be
inverted and concatenated. Through every point $p$,
Lemma~\ref{lem:patch} gives a patch in its orbit tangent to all
these fields and hence, by continuity, to all real control fields.

A trajectory through $p$ driven by an essentially bounded
measurable control stays in the patch for a short interval on both
sides of that time, within its domain. In local
coordinates flattening the patch, the normal components of the
fields vanish when the normal coordinate vanishes. The fields are
locally Lipschitz in the state uniformly over bounded amplitudes.
Gronwall's inequality applied to the normal coordinate gives the
assertion. Orbit membership is therefore locally constant along
the trajectory and hence constant on its interval. Global controllability with such controls therefore gives a
single orbit in state space. In the clock case
any two space-time points have a common later point reachable
from both by the prescribed-time hypothesis.

\smallskip
\noindent\textbf{Step 2. An open set can reach the target.}
Fix the target state, with its final time in the clock case.
From it the images of signed duration maps for the countably
many rational amplitude lists cover the space by Step~1. As in
Section~\ref{sec:upper}, Sard's theorem shows that some map has a
full-rank minor nonzero somewhere. The domain
of this duration map is open and connected. Any duration tuple can
be contracted to zero by shortening first the last segment and then
the preceding ones in reverse order. Polynomial fields are analytic,
so their local flows, and thus the minor, are real analytic on this
domain. By the identity theorem the minor cannot vanish on an open
box of strictly negative durations arbitrarily close to zero.
A full-rank point there gives an open set of endpoints. Reversing
the words, every point in this open set can reach the target
with positive durations. For a clock target $(y,T)$, $T>0$, take
the box so small that the open set lies in $\R^n\times(0,T)$.

\smallskip
\noindent\textbf{Step 3. Enter the open set.}
Let $x$ be a trajectory for an essentially bounded measurable
control $u$ on $[0,S]$. Average $u$ on $j$ equal subintervals,
rounding the averages to rational vectors with error at most $1/j$.
The resulting step functions $u_j$ are uniformly bounded and
converge in $L^1$ by density of continuous functions and the
$L^1$ contraction property of averaging.

Let $x_j$ start at $x(0)$ under $u_j$. On a compact tube about $x$
and a common bounded control box, take a Lipschitz constant $L$ for
the polynomial field in both arguments. Until a first exit from
the tube, Gronwall's inequality gives
\[
 \sup_{0\le s\le t}\norm{x_j(s)-x(s)}
 \le L e^{Lt}\int_0^t\norm{u_j(s)-u(s)}\,ds .
\]
For large $j$ the bound precludes exit on $[0,S]$. Hence the
approximating trajectories exist throughout and their endpoints
converge.

From the given initial state, use an essentially bounded measurable
control to reach a point of the open set in Step~2, at the indicated
time in the clock case. A sufficiently close approximation enters that
same open set. Concatenation gives the required exact transfer.
\end{proof}

Theorem~\ref{thm:class} for unrestricted polynomial codes follows
from Proposition~\ref{prop:exact}, Lemma~\ref{lem:proj} and
Section~\ref{sec:upper}. Proposition~\ref{prop:classes} transfers
the classifications to every intermediate control class. The
fixed-direction restriction remains to be proved.

%% file: one-input.tex
\section{Quadratic drift with one additive input}\label{app:one}

We prove the remaining assertion of Theorem~\ref{thm:class} by
transforming \eqref{damped}. All terms of degree greater than two
occur in one equation. Two changes of the height coordinate will
remove them. To replace the resulting inputs by a single input,
we will use rotations with distinct angular velocities. Several
operations in the construction hold initially only in the closure
of a reachable set. We first give the criterion that recovers exact
arrival at the prescribed time.

\subsection{Exact arrival after adjoining states}
For a smooth system on $\R^n$ write
$\widehat f_u=(f(\,\cdot\,,u),1)$ for its fields with the clock
adjoined. Consider the condition
\begin{equation}\label{tangent}
\begin{gathered}
 \text{Every nonempty smooth embedded submanifold tangent to all}\\
 \text{the fields $\widehat f_u$ has dimension $n+1$.}
\end{gathered}
\end{equation}
The submanifold can be a local patch. For \eqref{damped}, varying
$Y$ alone changes only $\dot h$, and the term $-\norm{Y-bx}^2$
ensures that the dependence is nonconstant. With $b$ fixed, varying
$u,v$ gives arbitrary changes of $(\dot x,\dot z)$. Thus differences
of the augmented fields span all spatial directions, and one field
adds the time direction. This proves \eqref{tangent}.

We will approximate both endpoint and arrival time. To recover
an exact transfer we use an open set of backward endpoints.
For a related intersection argument without a clock in the
homogeneous case, see \cite[Proposition~6]{HC}.

\begin{lemma}\label{lem:clock}
Suppose a smooth control system on $\R^n$ satisfies \eqref{tangent}.
For every $p\in\R^n$, suppose that the closure in $\R^{n+1}$ of
the endpoints of finite control words from $(p,0)$ for the
augmented system contains $\R^n\times(0,\infty)$. Then for all
$p,q\in\R^n$ and $T>0$ a finite control word takes $p$ to $q$
in time $T$.
\end{lemma}
\begin{proof}
From $(q,T)$ run the fields $-\widehat f_u$ for positive durations
of sum less than $T$. By Lemma~\ref{lem:patch} the endpoints contain
a nonempty smooth patch tangent to all these fields, hence also
to the $\widehat f_u$. By \eqref{tangent} the patch has dimension
$n+1$, so it is open in $\R^n\times(0,T)$. The closure hypothesis
therefore gives a point of the patch reached by an actual forward
word from $(p,0)$. If the clock there reads $t$, the forward word
has duration $t$ and the backward word has duration $T-t$.
Reversing the latter and concatenating proves the assertion.
\end{proof}

We will use two operations on polynomial systems satisfying
\eqref{tangent}. Both preserve this condition. If the old system
also allows steering in every positive time, so does the new one.
For the negative instances we use the closed set $\{V\le H_B\}$
from \eqref{barrier}, or $\{V\le0\}$ when there is no integer
solution. Invariance here and below is for all essentially bounded
measurable controls on finite intervals. Under each operation the
projection onto the old state variables is surjective and takes
trajectories to trajectories for controls of this class. Thus the
inverse image of a nonempty proper closed forward invariant set
remains such a set. Both operations also preserve existence on
all finite intervals in both time directions for this control class.

\smallskip
\noindent\emph{Adjoining an independently controlled variable.}
Add $\dot y=P(x,u)+w$ with a new vector control $w$. Along a
given old trajectory of duration $T>0$, take the constant
\[
 w=T^{-1}\left(y_{\rm out}-y_{\rm in}
                     -\int_0^T P(x(t),u(t))\,dt\right).
\]
In our application $P$ is polynomial. Existence follows by
integration. Varying $w$ shows that all constant $y$ directions
are tangent to any patch in \eqref{tangent} for the new system.
Such a patch is locally a product of a patch in $(x,\theta)$ and
an open $y$ box. Indeed, a slice at fixed $y$ is transverse to
the patch, and local translations along the tangent $y$ directions
extend the intersection to a patch of the original dimension.
The base patch is tangent to all old fields, so it has full
dimension.

\smallskip
\noindent\emph{Turning inputs into states.}
For polynomial $f$ replace $\dot x=f(x,u)$ by
\begin{equation}\label{int}
 \dot x=f(x,u),\qquad \dot u=w .
\end{equation}
Sontag and Qiao \cite[Theorem~5]{SQ} prove equivalence of
ordinary controllability before and after this extension for an
open connected input set, here $\R^m$.
For \eqref{tangent} the local product argument applies to the $u$ directions.
The base patch is tangent to the old augmented fields for $u$ in
an open box. At each base point their normal components are
polynomials in $u$, so they vanish for all $u$. This gives
\eqref{tangent} for \eqref{int}. On finite intervals an essentially
bounded measurable $w$ produces a bounded continuous $u$, so the
old state solves the original equation with an admissible
measurable control. This proves the existence and projection
assertions.

To join two extended states, choose an old control word giving
the required $x$ transfer at the requested time. Retain all its
constant pieces and insert short linear ramps at the beginning,
between pieces and at the end, including the prescribed initial
and final values of $u$. The derivative $w$ is piecewise constant.
Along the ramps $u$ remains bounded independently of the ramp
durations. On a compact neighborhood of each old switching point
the field is bounded, so the ramp maps on $x$ tend locally to the identity.
Continuous dependence on the remaining pieces gives convergence
of both the endpoint and total time. This gives the closure
hypothesis of Lemma~\ref{lem:clock} for \eqref{int}. Together with
\eqref{tangent} it gives exact arrival at the requested time.

\subsection{Two changes of the height coordinate}
Apply \eqref{int} to all inputs of \eqref{damped}. Write $H$ for
the old $h$, let $q=(x,z,u,v,b,Y)$ and denote the new inputs by
$\nu$. Thus
\begin{equation}\label{fiber}
 \dot q=f_0(q,\nu),\qquad \dot H=-H+P(q),\qquad \deg P\le4 .
\end{equation}
Only $\dot z$ has quadratic terms in the first equation. In
particular $\dot x=u$, and $\dot u,\dot Y$ are linear in $\nu$.

Write $P=P_{\le3}+\sum_i P_i Q_i^*$, where $P_{\le3}$ has
degree at most three. The following pairs give the quartic part
by expansion of \eqref{loss} and \eqref{damped}.
\begin{equation}\label{quartic}
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|c|c}
 P_i & Q_i^* &\text{multiplicity}\\ \hline
 -A^2\norm x^2-b^2-4\norm v^2&\norm x^2&1\\
 -x_1^2 & x_0^2&1\\
 -x^\top A_jY & x^\top A_jY &\ell
\end{array}
\end{equation}
For each pair adjoin $\dot\rho_i=P_i+\mu_i$ with a fresh input
$\mu_i$ and put $H=h_1+\sum_i\rho_i Q_i^*$. Differentiating gives
\begin{equation}\label{cubic}
 \dot h_1=-h_1+P_{\le3}
          -\sum_i\bigl((\rho_i+\mu_i)Q_i^*
                              +\rho_i DQ_i^* f_0\bigr).
\end{equation}
Since $Q_i^*$ uses only $x,Y$, the derivatives $DQ_i^* f_0$ have
degree at most two and are affine in the inputs.

Every cubic monomial of \eqref{cubic} contains a component of $x$ or
$u$. Indeed, the cubic contributions in $P_{\le3}$ come from
$x_1^2W(x_0)$, $(b-A R^2)^2$ and $\norm{Y-bx}^2$, and each contains
$x$. Each $Q_i^*$ in \eqref{quartic} has an $x$ factor in every
monomial, and differentiating such a factor replaces it by a
component of $u$. Choose one such factor per cubic monomial in a
fixed order. Grouping by the $2D$ coordinate functions $L_j$ of
$(x,u)$, we get
\[
 \dot h_1=-h_1+P'_{\le2}+\sum_{j=1}^{2D}P'_j L_j .
\]
Here $P'_j$ is homogeneous quadratic or zero. Each $P'_j$ and
$P'_{\le2}$ is affine in $(\nu,\mu)$ since the extracted factor
is a state. Adjoin $\dot\zeta_j=P'_j+\kappa_j$ with independent
inputs and put $h_1=h_2+\sum_j\zeta_j L_j$. We obtain
\[
 \dot h_2=-h_2+P'_{\le2}
     -\sum_j\bigl((\zeta_j+\kappa_j)L_j+\zeta_j DL_j f_0\bigr).
\]
The derivatives $DL_j f_0$ are linear, so the last equation is
quadratic and affine in the inputs. Both changes of height
are polynomial diffeomorphisms with polynomial inverses. Thus all
properties established for the extensions pass to the new variables,
with no restrictions on initial or terminal auxiliary states.
In particular, the invariant set is described by substituting the
two expressions for $H$ and $h_1$ in the original height inequality.

Writing $X=(q,\rho,\zeta,h_2)$ and $w=(\nu,\mu,\kappa)$ gives
\begin{equation}\label{multi}
 \dot X=g(X)+B(X)w,\qquad \deg g\le2,\quad\deg B\le1 .
\end{equation}
The dimension of $q$ is $7D+1$ and there are $4D+1$ components of
$\nu$. Reserving $\ell+2$ coordinates $\rho_i$ and $2D$ coordinates
$\zeta_j$ even when coefficients vanish, the state and input
dimensions of \eqref{multi} are respectively
\begin{equation}\label{counts}
 n=9D+\ell+4,\qquad m=6D+\ell+3 .
\end{equation}

\subsection{One input and a family of rotations}
We now realize the inputs of \eqref{multi} as outputs of a system
with one input. Put $p=\lceil m/2\rceil$ and let
$C:(\R^2)^p\to\R^m$ project onto the first $m$ scalar components.
For $j=1,\ldots,p$ define
\[
 \omega_j=2j-1,\qquad (\Omega y)_j=\omega_j Jy_j,\qquad
 c_j=(0,1/\omega_j)^\top,\qquad \beta_j=e .
\]
Then $\Omega c=-\beta$ and $\exp(\pi\Omega)=-I$. Add $y,\alpha$
as states and take the scalar input $v_*$ in
\begin{equation}\label{scalar}
\begin{aligned}
 \dot X&=g(X)+B(X)C(y-\alpha c),\\
 \dot y&=\alpha\Omega(y-\alpha c)=\alpha\Omega y+\alpha^2\beta,
 &\quad \dot\alpha&=v_* .
\end{aligned}
\end{equation}
The drift is quadratic and rational. Given an essentially bounded
measurable $v_*$ on a finite interval, we integrate first for
$\alpha$, then solve a linear equation for $y$. The resulting
input $C(y-\alpha c)$ to \eqref{multi} is continuous and bounded.
Thus $X$ also exists throughout the interval, in either time
direction. In particular the set obtained from $\{V\le H_B\}$
in the bounded case pulls back under $(X,y,\alpha)\mapsto X$
to a forward invariant set for \eqref{scalar}.

We prove the steering assertion for \eqref{scalar} in three
steps. For background on enlarging
a family of fields without changing reachable closures, see
\cite[Lemmas~4.14--4.15]{HM}. Throughout Steps~1 and~2 let
$\mathcal C$ be the closure of the reachable set in state and
time from an arbitrary fixed initial state with clock zero. Each
positive-time constant-control flow preserves $\mathcal C$ by
continuous dependence and concatenation.

\smallskip
\noindent\textbf{Step 1. Translations along $\beta$ in both directions.}
First, at any point of $\mathcal C$ one can change $\alpha$ by
any $a$ without changing the remaining coordinates or the clock.
Use $v_*=a/\delta$ for time $\delta$ and let $\delta\downarrow0$.
The other coordinates move by amounts tending to zero since
$\alpha$ stays in a fixed compact interval. Thus in $\mathcal C$
we may set $\alpha$ to any finite value, evolve with $v_*=0$, and
restore $\alpha$. We use this fact for each fixed value before
passing to a large-parameter limit.

Let $R>0$ now denote a parameter independent of the state.
For $\alpha=R$ and duration $t/R^2$, $t\ge0$, the rescaled
field on $(X,y)$ on $[0,t]$ converges locally in $C^1$ to
$(0,\beta)$. Thus $\mathcal C$ admits $y\mapsto y+t\beta$
with $X,\alpha$ and time fixed. Here and below, convergence of
solutions follows by applying Gronwall's inequality in a compact
tube about the limiting solution up to a first exit. In particular
the argument only requires the limiting path to exist on the
specified compact interval.

To get the opposite translation it suffices to realize the
reflection $y\mapsto-y$. A rapid rotation can displace $X$ by
an amount of order one. Since $B$ depends on $X$, we will undo
that displacement by traversing a limiting path in reverse.

For constant $\alpha=a$ the solution from $y^0$ is
$ac+\exp(at\Omega)(y^0-ac)$. In each of the four intervals
below, let $\sigma$ be elapsed time on that interval multiplied
by $R$. By \eqref{scalar},
\begin{equation}\label{reversed}
 \frac{dX}{d\sigma}=\frac{g(X)}{R}+B(X)Cw_R(\sigma),
 \qquad w_R=\frac{y-\alpha c}{R}.
\end{equation}
The third column of \eqref{turns} gives the exact endpoints
in terms of the original $y^0$. The convergence in the fourth
column is uniform on each interval.
\begin{equation}\label{turns}
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|c|c|c}
 \alpha & \text{length in }\sigma &y\text{ at end}&\lim w_R(\sigma)\\ \hline
 R  &\pi   &-y^0+2Rc&-\exp(\sigma\Omega)c\\
 2R &\pi/2 & y^0+2Rc&0\\
 R  &\pi   &-y^0&\exp(\sigma\Omega)c\\
 -R &2\pi  &-y^0&\exp(-\sigma\Omega)c
\end{array}
\end{equation}
For example, the second row starts with $y-2Rc=-y^0$, whose
norm is unchanged by the rotation. The limiting equation in
\eqref{reversed} is affine in $X$ and has a solution through all
four intervals. Convergence at the end of each interval gives
convergence of the initial data for the next one. In the
limit the second row leaves $X$ fixed. Joining the first and third
rows gives the input $w(\sigma)=-\exp(\sigma\Omega)c$ on
$[0,2\pi]$ before applying $C$, since $\exp(\pi\Omega)=-I$.
The last row gives
\[
 \exp(-\sigma\Omega)c=-w(2\pi-\sigma).
\]
By uniqueness in the limiting equation, the last row traces
the same path backward. The final $X$ tends to the initial $X$,
the final $y$ is $-y^0$, and the time tends to zero.
Thus $\mathcal C$ is invariant under the reflection. Reflecting before and after a
positive translation gives the opposite translation.

\smallskip
\noindent\textbf{Step 2. Arbitrary translations and joint density.}
Suppose arbitrary translations by multiples of $d_0$ in $y$ are
available at fixed $X,\alpha$ and time. Set $\alpha=R$, translate
by $R^2d_0$, evolve for $t/R^3$, translate back and restore $\alpha$.
During the evolution write the actual planar state as $y+R^2d_0$
and let $\sigma$ be elapsed time multiplied by $R^3$. With
primes denoting derivatives in $\sigma$, on $[0,t]$ we get
\[
\begin{aligned}
 X'&=R^{-3}\bigl(g(X)+B(X)C(y-Rc)\bigr)+R^{-1}B(X)Cd_0,\\
 y'&=\Omega d_0+R^{-2}\Omega y+R^{-1}\beta .
\end{aligned}
\]
Letting $R\to\infty$ gives a translation by $t\Omega d_0$.
Replacing $d_0$ by $-d_0$ gives the opposite direction.
Inductively all $\Omega^k\beta$ are available. The even powers
$k=0,2,\ldots,2p-2$ have first components given by the Vandermonde
matrix on the distinct nodes $-\omega_j^2$ and second components
zero. Their images under $\Omega$ span all second components.
Finite sums therefore give every translation in $y$.

To realize any constant $w$ of \eqref{multi} in $\mathcal C$,
take $\alpha=0$ and $Cy=w$. Then $y$ stays fixed under $v_*=0$.
This simulates a word of \eqref{multi} segment by segment, with
the same durations. Translations set the final $y,\alpha$ arbitrarily.
When \eqref{projection} holds, \eqref{multi} allows every transfer
at every positive time. Thus $\mathcal C$ contains every state at
every positive time, as required in Lemma~\ref{lem:clock}.

\smallskip
\noindent\textbf{Step 3. Exactness.}
Let a smooth patch be tangent to the augmented fields of
\eqref{scalar}. Their differences give the tangent direction
$\partial_\alpha$. Write $F$ for the augmented field with $v_*=0$
and $E_d$ for the constant $y$ field in direction $d$.
Brackets of tangent fields are tangent, as one sees in coordinates
flattening the patch. With $[X,Y]=DY\,X-DX\,Y$ we have
\[
 [\partial_\alpha,[\partial_\alpha,F]]=2E_\beta,\qquad
 [\partial_\alpha,[E_d,F]]=E_{\Omega d}.
\]
By the same Vandermonde calculation all $y$ directions are tangent.
The patch is locally a product over $(X,\theta)$. Its base is tangent
to $(g(X)+B(X)C(y-\alpha c),1)$ for $(y,\alpha)$ in an open box.
Affine dependence and surjectivity of $C$ give tangency to every
augmented field of \eqref{multi}. Thus \eqref{tangent} passes to
\eqref{scalar}. When \eqref{projection} holds, Step~2 supplies
the other hypothesis of Lemma~\ref{lem:clock}, so we obtain
exact steering at each positive time.

\subsection{Integer coefficients and separation of fixed boxes}
The restriction to integer drift in \eqref{one} costs no extra
states. In fact, the two cases needed for nonrecognition can also
be separated using two boxes specified independently of the input
equation. Fix the $d,\ell$ of Lemma~\ref{lem:proj} and write
$n_*=n+2\lceil m/2\rceil+1$ with $n,m$ from \eqref{counts}.
The value of $n_*$ depends only on the chosen polynomial for
\eqref{initialsegment}, independently of the machine index. For a set $S$ put
$\Reach(S)=\bigcup_{x\in S}\Reach(x)$.

\begin{corollary}\label{cor:boxes}
Let $C_0=[-1,1]^{n_*}$ and $D_0=8e_1+C_0$. Even with the promise
that \eqref{one} either admits all transfers in every prescribed
positive time or satisfies
$\overline{\Reach(C_0)}\cap D_0=\varnothing$, no algorithm halts
in every instance of the second kind and in none of the first.
The steering assertion uses piecewise constant controls and the
separation allows essentially bounded measurable controls.
\end{corollary}
\begin{proof}
Use \eqref{initialsegment} with a machine that ignores its input
and simulates a specified computation. If that computation halts,
\eqref{projection} holds. If it never halts, there is no solution
and $\{V\le0\}$ is forward invariant even for essentially bounded
measurable controls. Its pullback to \eqref{scalar} uses
\[
 V=h_2+P_*(q,\rho,\zeta)+\ip{z}{U(x)},\qquad
 P_*=\sum_i\rho_i Q_i^*+\sum_j\zeta_j L_j .
\]
Let $L_*=1+2D+\sum_\mu |(P_*)_\mu|$, summing over coefficients.
Use $\xi_1=2+h_2/L_*$ as the first coordinate, leaving all
others unchanged with $\alpha$ last. On both boxes all variables
in $P_*$ and all scalar components of $z$ have absolute value
at most one. Thus $|V-h_2|\le L_*-1$, which gives $V\le-1$
on $C_0$ and $V\ge5L_*-(L_*-1)\ge5$ on $D_0$.
The closed invariant set separates them.

Finally multiply the drift by a positive common denominator $a$.
The corresponding trajectory is $\xi(at)$ with input $a u(at)$,
so the input direction stays fixed and positive times are rescaled
bijectively. A recognizer as in the statement would recognize
nonhalting computations.
\end{proof}

The same clearing of denominators applies to all instances of
Lemma~\ref{lem:proj}, including those for which
$\{|k_1|:k\text{ solves }\eqref{integer}\}$ is nonempty and bounded.
In that case we use the pullback of $\{V\le H_B\}$, where $B$
bounds this set of absolute values. The transformations are effective and the dimensions in \eqref{counts}
are fixed there. This proves the lower bounds for \eqref{one} and
completes the proof of Theorem~\ref{thm:class}.

%% file: endmatter.tex
\section*{Reproducibility}

The accompanying archive includes rational coefficient files for
Example~\ref{ex:seven} and a verifier for the finite covers in
Section~\ref{sec:upper}, including the two boxes in
Example~\ref{ex:escape}. It also checks the changes of coordinates
in Appendix~\ref{app:one} on a finite set of inputs. The file
\path{reproduce/README.md} gives the commands and expected results.
The original Lean supplement checks selected algebraic implications
under explicit hypotheses.

A separate Lean~4 proof covers all eight claims of Theorem~\ref{thm:class}
for the four combinations of system class and arrival-time convention
(\href{https://github.com/h-lu/polynomial-global-controllability/tree/0d435bec03c707877de0b66c6e9dfb937af8703c/formalization}{source code}
and \href{https://github.com/h-lu/polynomial-global-controllability/actions/runs/50692196031}{verification record} on GitHub).

\section*{Disclosure on AI Use}

OpenAI Codex was used extensively to develop the constructions
and proofs, to locate and compare sources, to draft and revise the
manuscript, and to write and run the computational tests. The author
used Codex for both the algebraic checks and the Lean~4 formalization
of Theorem~\ref{thm:class}. This revision also draws on an automated internal
review of the mathematics, citations and exposition organized by
the author in preparation for submission.
The author assumes responsibility for all content.

%% file: global-controllability.bbl
\begin{thebibliography}{99}

\bibitem{BCFS}
U. Boscain, D. Cannarsa, V. Franceschi, and M. Sigalotti,
\href{https://doi.org/10.5802/crmath.538}{\emph{Local controllability
does imply global controllability}},
C. R. Math. Acad. Sci. Paris, 361 (2023), pp.~1813--1822.

\bibitem{GS}
K.~A. Grasse and H.~J. Sussmann,
\emph{Global controllability by nice controls},
in Nonlinear Controllability and Optimal Control, H.~J. Sussmann,
ed., Marcel Dekker, New York, 1990, pp.~33--79.

\bibitem{HM}
D.~P. Herzog and J.~C. Mattingly,
\href{https://doi.org/10.1088/0951-7715/28/8/2823}{\emph{A practical
criterion for positivity of transition densities}},
Nonlinearity, 28 (2015), pp.~2823--2845.

\bibitem{LS}
J.~Liu and I.~O. Shevchenko,
\emph{Controllability of polynomial systems is undecidable and
not recursively enumerable},
\href{https://arxiv.org/abs/2610.26832v1}{arXiv:2610.26832v1},
19 October 2026.

\bibitem{Mat}
Yu.~V. Matiyasevich,
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{\emph{Diophantine
representation of enumerable predicates}},
Math. USSR-Izv., 5 (1971), pp.~1--28.

\bibitem{OPSW}
J. Ouaknine, A. Pouly, J. Sousa-Pinto, and J. Worrell,
\href{https://doi.org/10.1145/2933575.2934538}{\emph{Solvability of
matrix-exponential equations}},
Proc. 31st Annual ACM/IEEE Symposium on Logic in Computer Science,
2016, pp.~798--806. \href{https://arxiv.org/abs/1601.05002}{arXiv:1601.05002}.

\bibitem{PD}
B. Poonen,
\href{https://math.mit.edu/~poonen/papers/aws2003.pdf}{\emph{Hilbert's
tenth problem over rings of number-theoretic interest}},
Arizona Winter School lecture notes, 2003.

\bibitem{PS}
B. Poonen,
\href{https://doi.org/10.1017/CBO9780511756306.015}{\emph{Undecidable
problems: a sampler}}, in Interpreting G\"odel,
J. Kennedy, ed., Cambridge University Press, 2014, pp.~211--241.
\href{https://arxiv.org/abs/1204.0299}{arXiv:1204.0299}.

\bibitem{Ric}
D. Richardson,
\href{https://doi.org/10.2307/2271358}{\emph{Some undecidable problems
involving elementary functions of a real variable}},
J. Symbolic Logic, 33 (1968), pp.~514--520.

\bibitem{Sard}
A. Sard,
\href{https://doi.org/10.1090/S0002-9904-1942-07811-6}{\emph{The
measure of the critical values of differentiable maps}},
Bull. Amer. Math. Soc., 48 (1942), pp.~883--890.

\bibitem{SLL}
I.~O. Shevchenko, J. Liu, and X. Liu,
\emph{Global asymptotic stability of homogeneous polynomial vector
fields is undecidable},
\href{https://arxiv.org/abs/2610.12434v2}{arXiv:2610.12434v2},
3 November 2026.

\bibitem{So88}
E.~D. Sontag,
\href{https://www.sontaglab.org/FTPDIR/88cdcdec.pdf}{\emph{Some
complexity questions regarding controllability}},
Proc. 27th IEEE Conference on Decision and Control, 1988, pp.~1326--1329.

\bibitem{So}
E.~D. Sontag,
\href{https://doi.org/10.1109/CDC.1995.478585}{\emph{From linear
to nonlinear: some complexity comparisons}},
Proc. 34th IEEE Conference on Decision and Control, 1995, pp.~2916--2920.

\bibitem{SQ}
E.~D. Sontag and Y. Qiao,
\href{https://doi.org/10.1016/S0167-6911(98)00068-1}{\emph{Further
results on controllability of recurrent neural networks}},
Systems Control Lett., 36 (1999), pp.~121--129.

\bibitem{HC}
\texttt{spikeyang1030-maker} (repository owner),
\emph{Global controllability with homogeneous drift.
Rational certificates and undecidability in degree two},
public draft, 13 December 2026,
\href{https://github.com/spikeyang1030-maker/Homogeneous-Controllability/blob/9853e42ae54bbb28ed7c3c398cc98f16732f103d/paper/submission/main.tex}{GitHub
\path{spikeyang1030-maker/Homogeneous-Controllability}},
\path{paper/submission/main.tex}, commit \texttt{9853e42}.

\bibitem{Sun}
Z. Sun,
\emph{Deciding the order of an endpoint variation for polynomial integrators},
\href{https://hexagonmath.org/2612.02017v1}{Hexagon 2612.02017v1},
14 December 2026.

\bibitem{Yam}
B. Yamamoto,
\emph{Undecidability of global controllability for continuous-time
bilinear systems}, manuscript, 17 November 2026,
\href{https://github.com/Brunoly/continuous-time-bilinear-controllability-is-undecidable/blob/5a5b342d47598d8c5132b5e1ca378502b950c8e3/docs/continuous-bilinear-undecidability.md}{GitHub
\path{Brunoly/continuous-time-bilinear-controllability-is-undecidable}},
\path{docs/continuous-bilinear-undecidability.md},
commit \texttt{5a5b342}.

\end{thebibliography}
